\documentclass[11pt,letterpaper]{article}
\usepackage[top=.84in,bottom=.83in,left=.94in,right=.94in,headheight=14pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,tikz,fancyhdr,hyperref}
\definecolor{ink}{HTML}{173D51}
\definecolor{blueline}{HTML}{256584}
\definecolor{soft}{HTML}{DCEAF0}
\definecolor{warm}{HTML}{DDAF74}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=blueline,
pdftitle={How many graph densities force a generic step graphon?},
pdfsubject={Exact cardinality of a graphon forcing family},
pdfauthor={AI-generated research draft for Proofs and People}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}

\newcommand{\sq}{\mathbin{\sqcup}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\calF}{\mathcal F}
\newcommand{\calS}{\mathcal S}

\newcommand{\inner}[2]{\langle #1,#2\rangle}
\tikzset{edge/.style={draw=ink,line width=.85pt,line cap=round},v/.style={circle,fill=ink,inner sep=0,minimum size=3.7pt}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} How many graph densities force\\[.12em] a generic step graphon?\par}
\vspace{.55em}
{\small Research draft for Proofs and People \(\,\cdot\,\) 29 November 2026}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000064}{\underline{Proofs and People project P000064}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}\noindent
A \(q\)-step graphon has \(D=q-1+\binom{q+1}{2}\) free parameters. We prove that the minimum number of ordinary homomorphism densities that force a generic such graphon among all graphons is \(D+1=q(q+3)/2\). Each test graph may be disconnected. The familiar \(D\) star and bistar densities identify the target within the \(q\)-block model. One further test, a disjoint union of a four-cycle and a star, suffices for every target with distinct block degrees. Conversely, every list of at most \(D\) tests fails at a generic target as soon as competitors with one extra block are admitted. The lower bound allows the tests to depend on the target and places no bound on their orders.
\end{abstract}

\section{The count}
A \emph{graphon} is a symmetric measurable function \(W\colon[0,1]^2\to[0,1]\). The homomorphism density of a finite simple graph \(F\) is
\[
 t(F,W)=\int_{[0,1]^{V(F)}}\ \prod_{ij\in E(F)}W(x_i,x_j)\;\prod_{i\in V(F)}dx_i .
\]
Two graphons are \emph{weakly isomorphic} if these numbers agree for every \(F\). A family \(\calF\) \emph{forces} \(W\) in a class if every member of the class matching \(W\) on \(\calF\) is weakly isomorphic to \(W\). One test means one ordinary density \(t(F,\cdot)\), with one finite simple graph \(F\). In particular, \(t(F\sq H,U)=t(F,U)t(H,U)\).

Write \(\calS_q\) for graphons that are constant on the rectangles of a measurable partition into at most \(q\) parts. A \(q\)-part representation has positive masses \(\pi_i\) summing to one and symmetric edge probabilities \(p_{ij}\). Its block degrees are \(\delta_i=\sum_j\pi_jp_{ij}\). We call it \emph{degree-separated} if the \(\delta_i\) are distinct. Below, \emph{generic} means outside a countable union of proper real algebraic sets in the \(D\) free coordinates \((\pi_1,\ldots,\pi_{q-1},(p_{ij})_{i\le j})\) on the interior of the parameter space. This includes Lebesgue-almost every parameter choice.

\begin{theorem}\label{thm:main}
For a generic \(q\)-step graphon, the minimum numbers of tests in the following three classes of competitors are
\[
\begin{array}{c|ccc}
\text{competitor class}&\calS_q&\calS_{q+1}&\text{all graphons}\\ \hline
\text{minimum number of tests}&D&D+1&D+1 .
\end{array}
\]
The upper bounds hold for every degree-separated \(q\)-step target, including targets with some \(p_{ij}\in\{0,1\}\). A single list depending only on \(q\) attains each upper bound.
\end{theorem}

The upper bound has to deal with two possibilities left by the first \(D\) measurements. A competitor may have additional degree values, and it may have internal variation that its mean edge densities fail to detect. A star measures the first possibility through a nonnegative square. A four-cycle measures the second through an operator inequality. Their equality conditions can be imposed by a single ordinary graph precisely because both inequalities hold under the same initial measurements.

\clearpage
\section{The forcing family and its antecedents}
Let \(S_k=K_{1,k}\). Let \(B_{ab}\) be the tree formed from an edge by attaching \(a\) new leaves to one endpoint and \(b\) to the other. Define
\begin{align}
 \calF_0 &=\{S_k:1\le k\le 2q-1\}
       \ \cup\ \{B_{ab}:1\le a\le b\le q-1\}, \label{eq:list}\\
 \calF &=\calF_0\cup\{C_4\sq S_{2q}\}. \nonumber
\end{align}
There are \(2q-1+\binom q2=D\) graphs in \(\calF_0\). The final disconnected test has \(2q+5\) vertices. When \(q=2\), the four connected graphs in \(\calF_0\) are an edge, a 2-edge path, a claw and a 3-edge path.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}\draw[edge](-.28,0)--(.28,0);\foreach \x in {-.28,.28}\node[v] at (\x,0){};\node at (0,-.65){\(S_1\)};\end{scope}
\begin{scope}[xshift=1.85cm]\draw[edge](-.37,-.14)--(0,.16)--(.37,-.14);\foreach \x/\y in {-.37/-.14,0/.16,.37/-.14}\node[v] at (\x,\y){};\node at (0,-.65){\(S_2\)};\end{scope}
\begin{scope}[xshift=3.7cm]\foreach \a in {90,210,330}{\draw[edge](0,0)--(\a:.36);\node[v] at (\a:.36){};}\node[v] at (0,0){};\node at (0,-.65){\(S_3\)};\end{scope}
\begin{scope}[xshift=5.58cm]\draw[edge](-.49,-.14)--(-.16,.14)--(.16,-.14)--(.49,.14);\foreach \x/\y in {-.49/-.14,-.16/.14,.16/-.14,.49/.14}\node[v] at (\x,\y){};\node at (0,-.65){\(B_{11}\)};\end{scope}
\begin{scope}[xshift=8.02cm]\draw[edge](-.84,-.24)rectangle(-.36,.24);\foreach \x/\y in {-.84/-.24,-.84/.24,-.36/-.24,-.36/.24}\node[v] at (\x,\y){};\begin{scope}[xshift=.44cm]\foreach \a in {45,135,225,315}{\draw[edge](0,0)--(\a:.40);\node[v] at (\a:.40){};}\node[v] at (0,0){};\end{scope}\node at (-.03,-.65){\(C_4\sq S_4\)};\end{scope}
\end{tikzpicture}

{\small Figure 1. The five tests for two parts. The square and the four-leaf star form one test graph.}
\end{center}

\paragraph{From quasirandomness to finite forcibility.}
The one-block case goes back to the quasirandomness theorem that edge and four-cycle densities force a constant graphon. The origins include work of Rödl and Thomason and the equivalent properties of Chung, Graham and Wilson \cite{Rodl,Thomason,CGW}. Lovász and Sós established finite forcing for every step graphon \cite{LSos}. Lovász and Szegedy developed finite forcibility as a general theory \cite{LSz}. Subsequent work quantified the maximum \emph{order} of the tests. For distinct block degrees, Spencer obtained \(8q-4\), and Grzesik, Král' and Pikhurko obtained \(2q+1\) for \(q\ge2\). The latter authors also give \(4q^2-q\) for general \(q\)-step targets, improving earlier bounds of Lovász and Sós and of Lovász \cite{Spencer,Lovasz,GKP}.

\paragraph{Recovery from moments.}
The statistical counterpart of a step graphon is a stochastic block model. Early work on recovering structure from small subgraphs includes Frank and Harary's triplet moments for affiliation models and Holland, Laskey and Leinhardt's formulation of stochastic blockmodels \cite{FH,HLL}. Allman, Matias and Rhodes studied identifiability for random graph mixtures. Bickel, Chen and Levina used moments of tree counts to recover block-model parameters under a rank hypothesis \cite{AMR,BCL}. The closest result is Remark~2 of Gunderson, Bravo-Hermsdorff and Orbanz. It states that the stars and bistars in \(\calF_0\) recover a degree-separated model with a given number of blocks. They explicitly connect the star calculation to Prony's method \cite{Prony,GBO}. We give the short moment argument because its matrices also constrain arbitrary graphons.

\paragraph{Where the extra test enters.}
The proof of Theorem~11 of Grzesik, Král' and Pikhurko yields the \(D+2\) connected tests \(\calF_0\cup\{S_{2q},C_4\}\). Their equations (6)--(9) impose the degree support, its masses and the cell averages. On expansion the one-root terms are stars, the terms with a joining edge are stars or bistars, and the terms with unjoined roots are products of stars. Their final step uses the four-cycle equality \cite[\S5]{GKP}. To save one test we prove that both remaining densities are minimized \emph{before} the degree support has been identified. We can then prescribe their product. Optimality requires a separate perturbation argument.

\clearpage
\section{\texorpdfstring{What the first \(D\) densities determine}{What the first D densities determine}}
All vertex integrals use Lebesgue measure. For any graphon \(U\) put
\[
 d_U(x)=\int_0^1 U(x,y)\,dy,\qquad
 m_k(U)=\int_0^1 d_U(x)^k\,dx,\qquad
 (T_U f)(x)=\int_0^1 U(x,y)f(y)\,dy .
\]
Thus \(m_0=1\) and \(m_k=t(S_k,U)\) for \(k\ge1\). Write \(d=d_U\), \(T=T_U\), and index the following two \(q\times q\) matrices by \(0,\ldots,q-1\).
\begin{equation}
 G_{ab}=\inner{d^a}{d^b}=m_{a+b},\qquad
 M_{ab}=\inner{d^a}{T d^b}.
 \label{eq:GM}
\end{equation}
Integrating out the leaves gives \(M_{ab}=t(B_{ab},U)\) for \(a,b\ge1\). Self-adjointness gives \(M_{ab}=M_{ba}\), and \(T1=d\) gives \(M_{0b}=m_{b+1}\). Thus \(\calF_0\) supplies \(m_0,\ldots,m_{2q-1}\), \(G\) and \(M\).

\begin{lemma}[Identification inside the block model]\label{lem:model}
Suppose \(W\) has \(q\) positive-mass parts with distinct degrees. Its \(\calF_0\)-densities determine its part masses and cell values up to simultaneous permutation, among all members of \(\calS_q\).
\end{lemma}
\begin{proof}
For the target, put \(V_{ai}=\delta_i^a\) and \(A=\operatorname{diag}(\pi_1,\ldots,\pi_q)\). Then \(G=VAV^{\mathsf T}\) is nonsingular. Every matching \(U\in\calS_q\) has at most \(q\) distinct degree values. Fewer than \(q\) would make \(G\) singular, so there are exactly \(q\), with one degree per part.

Let \(h(z)=z^q+c_{q-1}z^{q-1}+\cdots+c_0\) vanish at the \(q\) target degrees. Integrating \(d^a h(d)\) for \(a=0,\ldots,q-1\) gives the system
\[
 G(c_0,\ldots,c_{q-1})^{\mathsf T}=-(m_q,\ldots,m_{2q-1})^{\mathsf T}.
\]
The monic polynomial with the competitor's degrees as roots satisfies the same equations. Uniqueness of the solution identifies the roots. Ordering them fixes \(V\). The equations \(m_a=\sum_i\pi_i\delta_i^a\) for \(0\le a<q\) then give the masses by Vandermonde inversion. Finally, if \(K=(p_{ij})\) is the matrix of cell values, then
\begin{equation}
                 M=V A K A V^{\mathsf T}. \label{eq:cells}
\end{equation}
Since \(V\) and \(A\) are invertible, this recovers \(K\). Equal ordered parameters give weakly isomorphic graphons by sampling the same block labels.
\end{proof}

For an \emph{arbitrary} matching \(U\), the functions \(1,d,\ldots,d^{q-1}\) still have Gram matrix \(G\). They are linearly independent even when \(d\) takes infinitely many values. Write \(L_U\) for their span and \(\Pi\) for orthogonal projection onto \(L_U\). In this basis the compression \(\Pi T\Pi\) restricted to \(L_U\) has matrix \(G^{-1}M\). The coefficients of \(\Pi T d^b\) solve \(Gc=M_{\cdot b}\). On a degree-separated target \(L_W\) is exactly the space of functions constant on each part, by polynomial interpolation. The target's integral operator has range in this space and vanishes on its orthogonal complement. It follows that \(\calF_0\) fixes a compression of the competitor with the same fourth trace as the whole target operator.

\clearpage
\section{Two inequalities and a single graph}
The operator fact below is the fourth-power instance of contraction under orthogonal compression. Its graphon interpretation comes from the expression of even-cycle densities as Schatten norms \cite{Hatami}. For a projection onto part-constant functions, four-cycle rigidity appears in Cooper, Král' and Martins \cite[Lemma~11]{CKM} and in the proof of Grzesik, Král' and Pikhurko \cite[Theorem~11]{GKP}. Related forms for conditional expectations and for stepping graphons appear in \cite[Lemma~4]{KLNS} and \cite{DGRHR}. Here the projection onto degree polynomials is available even while the competitor's degree classes are unknown.

\begin{lemma}[Fourth trace under compression]\label{lem:trace}
Let \(T\) be a self-adjoint Hilbert--Schmidt operator and \(\Pi\) an orthogonal projection. Then
\[
              \tr(T^4)\ge \tr((\Pi T\Pi)^4),
     \qquad \text{with equality exactly when }T=\Pi T\Pi .
\]
\end{lemma}
\begin{proof}
Set \(A=\Pi T\Pi\). The identity
\[
 \Pi T^2\Pi=A^2+B,\qquad B=\Pi T(I-\Pi)T\Pi
\]
writes \(\Pi T^2\Pi\) as a sum of positive operators. The Hilbert--Schmidt inner product of \(A^2\) and \(B\) is nonnegative since \(\tr(A^2 B)=\tr(ABA)\ge0\). Also \(S\mapsto\Pi S\Pi\) is an orthogonal projection on Hilbert--Schmidt space. Consequently
\[
              \|T^2\|_{\HS}^2\ \ge\ \|\Pi T^2\Pi\|_{\HS}^2
                     \ \ge\ \|A^2\|_{\HS}^2 .
\]
Equality of the ends implies \(T^2=\Pi T^2\Pi\). For \(f\perp\operatorname{im}\Pi\) we have \(\|Tf\|^2=\inner{T^2 f}{f}=0\). Self-adjointness now gives \(T=\Pi T\Pi\). The converse follows by substitution.
\end{proof}

\begin{proof}[Proof of the unrestricted upper bound in Theorem~\ref{thm:main}]
Let \(U\) match \(W\) on \(\calF_0\). By integrating around the cycle, \(t(C_4,U)=\tr(T_U^4)\). Lemma~\ref{lem:trace} and the compressed matrix from \eqref{eq:GM} give the first bound
\begin{equation}
 t(C_4,U)\ \ge\ \tr((G^{-1}M)^4)=t(C_4,W). \label{eq:lower-cycle}
\end{equation}
For the second, use again the monic polynomial \(h(z)=\prod_i(z-\delta_i)\). The polynomial \(h(z)^2-z^{2q}\) has degree at most \(2q-1\), so its integral against the degree distribution already agrees with the target's. Since \(h(d_W)=0\), we have the exact identity
\begin{equation}
 t(S_{2q},U)-t(S_{2q},W)=\int_0^1 h(d_U(x))^2\,dx\ \ge\ 0 .
 \label{eq:lower-star}
\end{equation}
If \(t(K_2,W)>0\), then \(d_W\) has positive mean and \(T_W\ne0\), so both target factors are positive. Matching the additional density \(t(C_4\sq S_{2q},\cdot)\) now makes the product of the two lower bounds an equality, so each factor attains its lower bound. The zero graphon is already forced by the edge density.

Equality in \eqref{eq:lower-star} places \(d_U\) on the \(q\) target degrees. Their masses are positive and agree with the target by the Vandermonde equations. Thus \(L_U\) consists of the functions constant on these degree classes. Equality in \eqref{eq:lower-cycle} gives \(T_U=\Pi T_U\Pi\). This last operator has kernel equal to the average of \(U\) on each degree rectangle. Equality of Hilbert--Schmidt operators is equality of kernels almost everywhere, so \(U\in\calS_q\). Lemma~\ref{lem:model} finishes the proof.
\end{proof}

\clearpage
\section{Why every shorter list fails generically}
Label the parts in increasing order of degree and work on the resulting open parameter set
\(\Omega\subset\mathbb R^D\), where all masses are positive and \(0<p_{ij}<1\). The boundary and the loci of degree ties have measure zero in the full parameter space. Any finite graph \(F\) has the block formula
\begin{equation}
 t(F,W_x)=\sum_{\phi:V(F)\to[q]}\;
       \prod_{v\in V(F)}\pi_{\phi(v)}
       \prod_{uv\in E(F)}p_{\phi(u)\phi(v)}, \qquad x\in\Omega .
 \label{eq:block}
\end{equation}
On eliminating \(\pi_q\), this is a polynomial in \(x\). Methods that vary graph densities through finite-dimensional parameter families go back to work on independence of graph counts \cite{ELS}. Grzesik, Král' and Pikhurko use the implicit function theorem to give distinct step graphons agreeing on all graphs of bounded order \cite[\S6]{GKP}. Lovász and Szegedy also use derivatives of density functionals in necessary conditions for finite forcibility \cite[\S7]{LSz}. Here the extra direction comes from a degree-preserving split of one block.

Fix a list of \(k\le D\) test graphs and write \(f:\Omega\to\mathbb R^k\) for its polynomial density map. Let \(r\) be its largest Jacobian rank on \(\Omega\). If \(r>0\), choose an \(r\times r\) Jacobian minor nonzero somewhere on \(\Omega\) and exclude its zero set. If \(r=0\), exclude nothing. At each remaining \(x_0\) the rank is locally constant. If \(r<D\), the constant-rank theorem gives a local level set of dimension \(D-r>0\). Choose a different nearby \(x\) on that level set. The ordered parameters distinguish the two graphons by Lemma~\ref{lem:model}. This proves the generic lower bound of \(D\) even when the competitors are restricted to \(\calS_q\).

It remains to rule out \(k=r=D\) for competitors in \(\calS_{q+1}\). Split the first part, of mass \(\pi_1\), into equal halves. Let \(s_x\) equal \(+1\) and \(-1\) on the respective halves and zero elsewhere. Define
\[
               U_{x,\tau}(u,v)=W_x(u,v)+\tau s_x(u)s_x(v).
\]
The interior hypothesis makes this an admissible graphon near \((x_0,0)\). It has at most \(q+1\) parts. The new density map \(\widetilde f(x,\tau)\) is polynomial by \eqref{eq:block} applied to the refined partition, whose split masses are \(\pi_1/2\). Its \(x\)-Jacobian at \((x_0,0)\) is \(Df(x_0)\), which is invertible. The implicit function theorem gives \(x(\tau)\in\Omega\) for all sufficiently small \(\tau\), with \(x(0)=x_0\) and
\begin{equation}
              \widetilde f(x(\tau),\tau)=f(x_0). \label{eq:level}
\end{equation}

To see that a nonzero \(\tau\) gives a different graphon, observe that \(s_x\) integrates to zero on each original part. The split leaves all row degrees unchanged at fixed \(x\). Also \(\inner{s_x}{d_{W_x}^a}=0\) for every \(a\ge0\), so \eqref{eq:GM} shows that \(U_{x,\tau}\) and \(W_x\) agree on \(\calF_0\). In operator form the added kernel is \(\tau s_x\otimes s_x\), and \(T_{W_x}s_x=0\). Its only possibly nonzero eigenvalue is \(\tau\|s_x\|_2^2=\tau\pi_1\), on a space orthogonal to the range of \(T_{W_x}\). Therefore
\begin{equation}
 t(C_4,U_{x,\tau})=t(C_4,W_x)+(\tau\pi_1)^4. \label{eq:split}
\end{equation}
If \(U_{x(\tau),\tau}\) were weakly isomorphic to \(W_{x_0}\), their \(\calF_0\)-densities would agree. Lemma~\ref{lem:model} would then give \(x(\tau)=x_0\), and \eqref{eq:split} would contradict equality of the four-cycle densities. Thus \eqref{eq:level} gives a genuine competitor.

There are countably many finite lists of finite graphs. Taking the union of their exceptional sets and restoring the finitely many possible labellings gives a single countable union of proper algebraic sets. Outside it the lower bounds hold simultaneously for every possible list. This completes the proof of Theorem~\ref{thm:main}. \hfill\(\square\)

\clearpage
\section{A two-block example and the connected-test question}
Take blocks of mass \(1/2\) and cell values \(p_{11}=1/4,\ p_{12}=1/2,\ p_{22}=3/4\). Their degrees are \(3/8\) and \(5/8\), so the five graphs pictured in Section~2 force this target. The split below explains why the four trees by themselves miss a change in the first diagonal rectangle.

\begin{center}
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,scale=1.25]
\definecolor{low}{HTML}{E0ECF1}\definecolor{mid}{HTML}{B8D2DF}\definecolor{high}{HTML}{7FA8BC}
\foreach \x in {0,4.65}{
 \begin{scope}[xshift=\x cm]
 \fill[low](0,1) rectangle(1,2);\fill[mid](1,1) rectangle(2,2);\fill[mid](0,0) rectangle(1,1);\fill[high](1,0) rectangle(2,1);
 \draw[edge](0,0)rectangle(2,2) (1,0)--(1,2) (0,1)--(2,1);
 \node at (1.5,1.5){\(\tfrac12\)};\node at (.5,.5){\(\tfrac12\)};\node at (1.5,.5){\(\tfrac34\)};
 \end{scope}
}
\node at (.5,1.5){\(\tfrac14\)};\node at (1,-.28){\(W\)};
\begin{scope}[xshift=4.65cm]
\fill[warm!57] (0,1.5)rectangle(.5,2) (.5,1)rectangle(1,1.5);
\draw[edge](.5,1)--(.5,2) (0,1.5)--(1,1.5);
\node at (.25,1.75){\(+\)};\node at (.75,1.75){\(-\)};\node at (.25,1.25){\(-\)};\node at (.75,1.25){\(+\)};
\node at (1,-.28){\(W+\tau s\otimes s\)};
\end{scope}
\draw[edge,->](2.45,1)--(4.18,1);
\end{tikzpicture}

\begin{minipage}{.85\textwidth}\small
Figure 2. The signs show the change from \(1/4\) on four equal subsquares. Each affected row gains as much as it loses. The first four tests keep their values, while the four-cycle density rises by \(\tau^4/16\) for \(0<|\tau|<1/4\).
\end{minipage}
\end{center}

For this example the first four measurements in the order shown in Figure~1 are
\[
 (m_1,m_2,m_3,t(B_{11},W))
       =\left(\frac12,\frac{17}{64},\frac{19}{128},\frac{9}{64}\right).
\]
The two moment equations from Lemma~\ref{lem:model} recover \(h(z)=z^2-z+15/64\), with roots \(3/8\) and \(5/8\). The corresponding lower bounds for \(t(S_4,U)\) and \(t(C_4,U)\) are \(353/4096\) and \(161/2048\). Thus a single prescribed product of explicit rational numbers suffices for the fifth measurement.

In fact the balanced split at fixed \(x\) preserves \emph{every} tree density. Expand a tree density using the two terms of \(U_{x,\tau}\). Every nonempty collection of edges bearing the perturbation is a forest with a leaf. Conditional on the original block labels, integrating out the sign at that leaf gives zero. The only surviving term is the original tree density. This is an example of the indistinguishability studied in Grebík and Rocha's theory of fractional isomorphism of graphons \cite{GR}. Equation~\eqref{eq:split} shows exactly how much a cycle sees in this example.

If tests must be connected, replacing \(C_4\sq S_{2q}\) by its two components gives \(D+2\) tests, each of order at most \(\max(4,2q+1)\). Our lower bound is still \(D+1\). For \(q=1\), the classical connected pair \(K_2,C_4\) attains \(D+1=2\). For \(q\ge2\), can one attain \(D+1\) with connected tests? A different issue arises when degrees coincide, since the degree polynomials then fail to separate parts. Both questions concern the target itself. The question of Král', Lovász, Noel and Sosnovec on the number of tests needed to force \emph{an extension} with a large prescribed restriction has different quantifiers \cite[\S4, concluding paragraph]{KLNS}.

\paragraph{Origin and verification status.}
This proposed proof and manuscript were generated by OpenAI ChatGPT in response to research prompts from Jonathan Noel. Noel is the submitter. The arguments and source comparisons have been examined in the AI-assisted drafting process. The exact-cardinality and priority claims are submitted for independent human review. The project is available for others to check, develop and write up.

\end{document}